\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{cmap}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.8cm]{geometry}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\title{A Chebyshev bound for the constant\\ in the Prouhet--Tarry--Escott problem}
\author{David Niedbala Giraudin\\\small Independent researcher, France\quad ORCID 0009-0009-1526-1178}
\date{18 November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $(A,B)$ be an ideal solution of size $n$ of the Prouhet--Tarry--Escott problem,
with constant $C$ defined by $\prod_i(x-a_i)-\prod_i(x-b_i)=C$, and let
$L$ be the diameter of $A\cup B$. We prove
\[
  |C|\ \le\ 4\left(\frac{L}{4}\right)^{\!n},
\]
with equality exactly for the configuration given by the roots of
$T_n\mp 1$, where $T_n$ is the Chebyshev polynomial of the first kind.
Equality is attained by integer solutions for $n\le 3$ and, by Niven's theorem,
is impossible for $n\ge 4$; for $n=4$, $n=5$ and $n=6$, however, we exhibit
infinite families of integer solutions, governed by a Pell equation, along which
the ratio $4^{n-1}|C|/L^{n}$ tends to $1$, so that the constant $4^{n-1}$
cannot be improved. The bounds on $C$ in the standard references are $p$-adic
throughout: they determine which prime powers divide $C$, and the present
inequality appears to be the first of archimedean type. Two further
consequences are recorded: an unconditional lower
bound for the height of any ideal solution, in terms of the known divisors
of the universal constant $C_n$, which yields the first such statements for
sizes $17\le n\le 20$, where no search has been published; and the observation
that the extremal configuration is exactly the trigonometric configuration
of Chen Shuwen, for which the analogous extremality statement for the
individual variables is an open conjecture. The present result is its proven
counterpart for the constant.
\end{abstract}

\section{Introduction}

For $n\ge 2$, two multisets of integers $A=\{a_1,\dots,a_n\}$ and
$B=\{b_1,\dots,b_n\}$ with $A\ne B$ form an \emph{ideal solution of size $n$}
of the Prouhet--Tarry--Escott (PTE) problem if
\begin{equation}\label{eq:pte}
  \sum_{i=1}^{n}a_i^{\,k}=\sum_{i=1}^{n}b_i^{\,k},\qquad k=1,2,\dots,n-1 .
\end{equation}
Throughout, $n$ denotes the \emph{size}; the degree is $n-1$. Ideal solutions
are known for $n\le 10$ and $n=12$; none is known for $n=11$ or $n\ge 13$.
We refer to \cite{Borwein,Caley,CMSV,Shuwen} for background.

Writing $F(x)=\prod_i(x-a_i)$ and $G(x)=\prod_i(x-b_i)$, condition
\eqref{eq:pte} is equivalent to $F-G$ being a nonzero constant,
\begin{equation}\label{eq:C}
  F(x)-G(x)=C .
\end{equation}
The arithmetic of $C$ has been studied since Kleiman \cite{Kleiman}, who proved
$(n-1)!\mid C$, and Rees and Smyth \cite{ReesSmyth}; the survey of Borwein and Ingalls
\cite{BorweinIngalls} and the search of Borwein, Lison\v{e}k and Percival
\cite{BLP} record the state of the question at the turn of the century; the current state of the
divisibility conditions, for $n\le 20$, is tabulated by Coppersmith,
Mossinghoff, Scheinerman and VanderKam \cite[Table~1]{CMSV}, and the
analogous questions over imaginary quadratic rings are treated by Caley
\cite{Caley}. These references are $p$-adic in nature: they assert that certain
prime powers divide $C$. The only archimedean information in them is the
trivial bound $|C|\le L^{n}$, immediate from the product formula
$|C|=\prod_{i}|b_j-a_i|$, valid for every $j$ \cite[E5]{Borwein}; no bound
limiting the \emph{size} of $C$ beyond it appears.\footnote{We have checked
this directly in \cite{Borwein}, \cite{BLP}, \cite{Caley},
\cite{CMSV}, \cite{ReesSmyth} and \cite{Shuwen}; Chen Shuwen has also confirmed
that no bound of this kind is known to him (personal communication). Theorem~\ref{thm:main} improves the trivial bound by the
factor $4^{\,n-1}$, which is $262144$ at $n=10$.}

Our result is such a bound. Set
\[
  L \;=\; \max(A\cup B)-\min(A\cup B),
\]
the diameter of the solution; note that $L$ is invariant under the
translations $x\mapsto x+t$ under which \eqref{eq:pte} is invariant, and
scales linearly under $x\mapsto \lambda x$, exactly as $|C|^{1/n}$ does.

\begin{theorem}\label{thm:main}
Let $(A,B)$ be an ideal solution of size $n$ of the PTE problem, with constant
$C$ and diameter $L$. Then
\begin{equation}\label{eq:main}
  |C|\ \le\ 4\left(\frac{L}{4}\right)^{\!n},
\end{equation}
or equivalently, in integral form, $4^{n-1}|C|\le L^{n}$.
\end{theorem}

The bound is sharp. Equality holds precisely when
\[
  F(x)=\widetilde T(x)+\tfrac{|C|}{2},\qquad G(x)=\widetilde T(x)-\tfrac{|C|}{2}
  \qquad\text{(or with $F$ and $G$ interchanged),}
\]
where $\widetilde T$ is the monic Chebyshev polynomial of degree $n$ for the
interval $[\min(A\cup B),\max(A\cup B)]$. After normalising that interval to
$[0,1]$, the $2n$ elements of $A\cup B$ then take the $n+1$ values
\begin{equation}\label{eq:nodes}
  \cos^{2}\!\left(\frac{j\pi}{2n}\right),\qquad j=0,1,\dots,n ,
\end{equation}
the extreme ones simply and the others doubly. For $n\le 3$ these values are
rational and equality is attained by genuine integer solutions: for $n=2$ by
$\{0,2\}$ versus $\{1,1\}$ with $|C|=1=4(2/4)^2$, and for $n=3$ by
$\{0,3,3\}$ versus $\{1,1,4\}$ with $|C|=4=4(4/4)^3$. For $n\ge 4$ equality is
impossible over $\mathbb{Q}$: it would force $\cos(\pi/n)$ to be rational,
which by Niven's theorem happens only for $n\in\{1,2,3\}$. Thus
\eqref{eq:main} is strict for every ideal solution of size $n\ge4$, although,
as the numerical table of Section~\ref{sec:verif} shows, it can be approached
closely.

Section~\ref{sec:proof} contains the proof, Section~\ref{sec:extremal}
discusses the extremal configuration and its relation to a conjecture of
Chen Shuwen, Section~\ref{sec:sharp} shows that the bound is approached
arbitrarily closely by integer solutions, Section~\ref{sec:height} records
the resulting height bounds, and Section~\ref{sec:verif} the numerical
verification.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Write $m_0=\min(A\cup B)$ and $M_0=\max(A\cup B)$, so $L=M_0-m_0$, and set
\begin{equation}\label{eq:H}
  H \;=\; \tfrac12\,(F+G),\qquad\text{so that}\qquad
  F=H+\tfrac{C}{2},\qquad G=H-\tfrac{C}{2}
\end{equation}
by \eqref{eq:C}. Thus $H$ is monic of degree $n$, and both $H+\frac{C}{2}$ and
$H-\frac{C}{2}$ split over $\mathbb{R}$ with all their roots in $[m_0,M_0]$.
Also $F'=G'=H'$.

\begin{lemma}\label{lem:crit}
Let $P$ be a monic polynomial of degree $n$ with all roots real, and let
$c_1\le\dots\le c_{n-1}$ be the roots of $P'$. Then
$(-1)^{n-j}P(c_j)\ge 0$ for $1\le j\le n-1$. Moreover, if $r$ denotes the
largest root of $P$ then $P(x)\ge0$ for $x\ge r$, and if $s$ denotes the
smallest root then $(-1)^nP(x)\ge0$ for $x\le s$.
\end{lemma}

\begin{proof}
Let $r_1\le\dots\le r_n$ be the roots of $P$. By Rolle's theorem and a count of
multiplicities, $r_j\le c_j\le r_{j+1}$ for $1\le j\le n-1$. On the open
interval $(r_j,r_{j+1})$, exactly $n-j$ roots of $P$ lie to the right, so
$P$ has constant sign $(-1)^{n-j}$ there; at the endpoints $P$ vanishes.
Hence $(-1)^{n-j}P(c_j)\ge0$. The two final assertions are immediate.
\end{proof}

\begin{lemma}\label{lem:altern}
Let $c_1\le\dots\le c_{n-1}$ be the roots of $H'$ and put
$x_0=m_0$, $x_j=c_j$ for $1\le j\le n-1$, and $x_n=M_0$. Then
$x_0\le x_1\le\dots\le x_n$, all $x_j$ lie in $[m_0,M_0]$, and
\begin{equation}\label{eq:altern}
  (-1)^{n-j}\,H(x_j)\ \ge\ \frac{|C|}{2},\qquad j=0,1,\dots,n .
\end{equation}
\end{lemma}

\begin{proof}
The roots of $H'=F'$ lie in the convex hull of the roots of $F$ by the
Gauss--Lucas theorem, hence in $[m_0,M_0]$; this gives the ordering.

For $1\le j\le n-1$, Lemma~\ref{lem:crit} applied to $F$ and to $G$ --- which
have the same derivative, hence the same critical points --- gives, with
$\sigma=(-1)^{n-j}$,
\[
  \sigma F(c_j)\ \ge\ 0,\qquad \sigma G(c_j)\ \ge\ 0 .
\]
Since $F-G=C$ we have $\sigma F-\sigma G=\sigma C$. If $\sigma C\ge0$ then
$\sigma C=|C|$ and $\sigma F(c_j)=\sigma G(c_j)+|C|\ge|C|$; if $\sigma C<0$
then $\sigma G(c_j)=\sigma F(c_j)+|C|\ge |C|$. In either case
$\sigma F(c_j)+\sigma G(c_j)\ge |C|$, that is,
$\sigma H(c_j)\ge |C|/2$ by \eqref{eq:H}.

At $x_n=M_0$ one of $F,G$ vanishes and the other, being monic and evaluated
at a point at least as large as all of its roots, is nonnegative by
Lemma~\ref{lem:crit}; its value there is $\pm C$, hence equals $|C|$. Therefore
$H(M_0)=|C|/2$, which is \eqref{eq:altern} for $j=n$. Symmetrically, at
$x_0=m_0$ one of $F,G$ vanishes and the other has sign $(-1)^n$ and absolute
value $|C|$, so $H(m_0)=(-1)^n|C|/2$ and $(-1)^{n}H(m_0)=|C|/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let
\[
  \widetilde T(x)\;=\;2\left(\frac{L}{4}\right)^{\!n}
  T_n\!\left(\frac{2x-m_0-M_0}{L}\right)
\]
be the monic Chebyshev polynomial of degree $n$ for $[m_0,M_0]$, where $T_n$ is
the Chebyshev polynomial of the first kind; it satisfies
\begin{equation}\label{eq:mu}
  \max_{x\in[m_0,M_0]}|\widetilde T(x)|=\mu:=2\left(\frac{L}{4}\right)^{\!n}.
\end{equation}

Assume, for contradiction, that $|C|/2>\mu$. Put $Q=H-\widetilde T$; since both
$H$ and $\widetilde T$ are monic of degree $n$, $\deg Q\le n-1$. Let
$\sigma_j=(-1)^{n-j}$. By Lemma~\ref{lem:altern} and \eqref{eq:mu}, for each
$j=0,\dots,n$,
\[
  \sigma_jQ(x_j)=\sigma_jH(x_j)-\sigma_j\widetilde T(x_j)
  \ \ge\ \frac{|C|}{2}-\mu\ >\ 0 .
\]
In particular $Q(x_j)\ne0$ for every $j$, and consecutive values
$Q(x_j),Q(x_{j+1})$ have opposite signs; this forces $x_0<x_1<\dots<x_n$ and
produces $n$ sign changes of $Q$ on $[m_0,M_0]$. Hence $Q$ has at least $n$
distinct real roots, while $Q\not\equiv0$ and $\deg Q\le n-1$: a contradiction.
Therefore $|C|/2\le\mu$, which is \eqref{eq:main}.
\end{proof}

\begin{remark}
Equality in \eqref{eq:main} forces $H=\widetilde T$. Indeed, if $|C|/2=\mu$
then $\sigma_jQ(x_j)\ge0$ for $j=0,\dots,n$, and the standard uniqueness
argument in Chebyshev's equioscillation theorem (see e.g.\
\cite[Ch.~2]{BorweinErdelyi}) shows that a polynomial of degree at most $n-1$
with a weakly alternating sign pattern at $n+1$ points of an interval must
vanish identically. Then $F=\widetilde T+\frac{C}{2}$ and
$G=\widetilde T-\frac{C}{2}$ with $|C|/2=\mu$, so $A\cup B$ is the set of
solutions of $T_n(u)=\pm1$ transported to $[m_0,M_0]$, which after
normalisation to $[0,1]$ is \eqref{eq:nodes}.
\end{remark}

\begin{remark}
Only the real-rootedness of $F$ and $G$ and the constancy of $F-G$ were used;
the integrality of $A$ and $B$ played no role. Theorem~\ref{thm:main}
therefore holds verbatim for ideal PTE solutions over any subring of
$\mathbb{R}$.
\end{remark}

\section{The extremal configuration}\label{sec:extremal}

The configuration \eqref{eq:nodes} is not new to the subject. In 2021 Chen Shuwen
discovered a trigonometric identity attached to the PTE problem which,
in the notation of \cite[Identity~10]{Shuwen}, reads as follows: if $(A,B)$ is
an ideal solution of size $n$ normalised so that $\min(A\cup B)=0$, and if
$\max A>\max B$, then
\begin{equation}\label{eq:shuwen}
  \frac{\max B}{\max A}\ \ge\ \sin^{2}\!\left(\frac{(n-1)\pi}{2n}\right)
  \;=\;\cos^{2}\!\left(\frac{\pi}{2n}\right),
\end{equation}
the right-hand side being exactly the second node in \eqref{eq:nodes}. The
statement is restated in \cite[Conjecture~2]{Shuwen} together with an explicit
description of the minimising configuration, which is precisely the pattern of
double roots of $T_n\mp1$. Inequality \eqref{eq:shuwen} has been verified on millions of numerical
solutions; no proof is available.

Thus the configuration \eqref{eq:nodes} is conjecturally extremal for the
individual variables and, by Theorem~\ref{thm:main}, provably extremal for the
constant. The two statements concern different functionals of the same
solution, and they are tight at the same place: for the ideal solution of size
$5$
\[
  \{0,664,701,1787,1788\}\ \text{ versus }\ \{188,189,1275,1312,1976\}
\]
quoted in \cite[(4.4)]{Shuwen} --- with $A$ the second set, so that
$\max A>\max B$ as \eqref{eq:shuwen} requires --- the left-hand side of
\eqref{eq:shuwen} exceeds the right-hand side by a factor $1.000387$, while
$|C|$ reaches $0.9981$ times the bound \eqref{eq:main}.

\section{Sharpness over the integers}\label{sec:sharp}

Equality in \eqref{eq:main} requires the configuration \eqref{eq:nodes}, which
is irrational for $n\ge4$. It is therefore natural to ask how closely integer
solutions can approach the bound. The answer is: arbitrarily closely, at least
for $n=4$, $n=5$ and $n=6$.

The four examples of Table~\ref{tab:shuwen} were supplied by Chen
Shuwen, who verified Theorem~\ref{thm:main} on them independently.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{clrr}
\hline
$n$ & solution & $4^{n-1}|C|/L^{n}$ & dev. \\
\hline
$4$ & $\{0,288,289,577\}$ vs. $\{84,85,492,493\}$ & $0.99996996$ & $0.5$ \\
$5$ & $\{0,421,422,1103,1104\}$ vs. $\{116,117,798,799,1220\}$ & $0.99998656$ & $0.5$ \\
$6$ & $\{0,466,467,1399,1400,1866\}$ vs. $\{124,126,931,935,1740,1742\}$ & $0.99995635$ & $2.0$ \\
$7$ & $\{0,344,431,1227,1270,1923,1966\}$ vs. $\{80,123,776,819,1615,1702,2046\}$ & $0.95984029$ & $45.8$ \\
\hline
\end{tabular}
\normalsize
\caption{Integer ideal solutions supplied by Chen Shuwen. The last
column is the largest deviation, in units of the original scale, of an
element from the nearest node of \eqref{eq:nodes} after normalisation
of $A\cup B$ to $[0,1]$.}
\label{tab:shuwen}
\end{table}

Their structure is visible once $A\cup B$ is normalised to $[0,1]$: the two
simple nodes $0$ and $1$ of \eqref{eq:nodes} are hit exactly, and each of the
$n-1$ double nodes is straddled by a pair of elements. For $n=4$ and $n=5$ that
pair is consecutive and the node is its exact midpoint, so the deviation from
\eqref{eq:nodes} is half a unit of the original scale; for $n=6$ the largest
deviation is two units, and for $n=7$ it is close to $46$, which is why that
example is markedly less tight.

This is not an accident, and the first three cases extend to infinite families.

\begin{proposition}\label{prop:pell}
\emph{(i)} Let $u,w$ be positive integers with $u^{2}-2w^{2}=1$ and $u>3$, and
put $m=(u-1)/2$ and $a=(u-w-1)/2$. Then
\[
  A=\{0,\,m,\,m+1,\,u\},\qquad B=\{a,\,a+1,\,2m-a,\,2m+1-a\}
\]
is an ideal solution of size $4$ with diameter $L=u$.

\emph{(ii)} Let $v,w$ be integers with $w>v>0$ and
$2w^{2}-6vw+2v^{2}-v-w-1=0$, and put $u=2(w-v)$. Then
\[
  A=\{0,\,u-v-1,\,u-v,\,u+w,\,u+w+1\},\qquad B=\{2u-x:\ x\in A\}
\]
is an ideal solution of size $5$ with diameter $L=2u$.

\emph{(iii)} Let $d,h,e$ be positive integers with $h$ odd, $e\equiv d\pmod2$ and
$e^{2}-3h^{2}=1-3d^{2}$, and put $a=(h-1)/2$ and $b=(e-d)/2$. Then
\[
  A=\{\pm a,\ \pm(a+1),\ \pm h\},\qquad B=\{\pm d,\ \pm b,\ \pm(b+d)\}
\]
is a symmetric ideal solution of size $6$ with diameter $L=2h$, and
\begin{equation}\label{eq:ratio6}
  \frac{4^{5}|C|}{L^{6}}\;=\;\Bigl(1-\frac{1}{h^{2}}\Bigr)^{\!2}
  \;-\;\frac{d^{2}\bigl(3h^{2}+1-4d^{2}\bigr)^{2}}{h^{6}}
  \;=\;1-\frac{2+9d^{2}}{h^{2}}+O\bigl(h^{-4}\bigr).
\end{equation}

In all three cases the defining equation has infinitely many solutions, and along
any of the families
\[
  \frac{4^{n-1}|C|}{L^{n}}\ \longrightarrow\ 1 .
\]
\end{proposition}

\begin{proof}
That each displayed pair satisfies \eqref{eq:pte} is a direct computation.

For (i), Pell's equation $u^{2}-2w^{2}=1$ has infinitely many solutions. For
(ii), solving the defining conic for $w$ gives discriminant
$20v^{2}+20v+9=5(2v+1)^{2}+4$, so its integer points correspond to the
solutions of $y^{2}-5X^{2}=4$ with $X=2v+1$; these are indexed by the
Fibonacci numbers, $X=F_m$ with $m$ even, and the integrality of $w$ selects
$m\equiv2\pmod 6$. There are infinitely many.

For (iii), both sides are symmetric about $0$, so the odd power sums vanish
identically and only $k=2$ and $k=4$ remain. Writing $S=(3h^{2}+1)/2$, which is
an integer because $h$ is odd, those two conditions read
\[
  b^{2}+(b+d)^{2}=S-d^{2},\qquad b^{4}+(b+d)^{4}=\tfrac{1}{2}S^{2}-d^{4},
\]
so that $b^{2}$ and $(b+d)^{2}$ are the roots of
$z^{2}-(S-d^{2})z+(\tfrac12 S-d^{2})^{2}$. Its discriminant is
$d^{2}(3h^{2}+1-3d^{2})=d^{2}e^{2}$, a square by the defining equation, and
substituting $3h^{2}=e^{2}+3d^{2}-1$ turns the two roots into
$\bigl((e-d)/2\bigr)^{2}$ and $\bigl((e+d)/2\bigr)^{2}$, which are perfect
squares; the only remaining condition is the Pell equation. For its infinitude, the
map $(e,h)\mapsto(7e+12h,\,4e+7h)$, multiplication by $(2+\sqrt3)^{2}$ in
$\mathbb{Z}[\sqrt3]$, preserves $e^{2}-3h^{2}$ and the parities of $e$ and of $h$; when
$d$ is odd the map $(e,h)\mapsto(2e+3h,\,e+2h)$ already serves, since it
interchanges those two parities and both are then odd. Admissible seeds are
$(e,h)=(1,1)$ for $d=1$, and $(e,h)=(4,3)$ and $(8,5)$ for $d=2$. The seeds
themselves give $A=B$ and only start the orbits; for $d=2$ the two orbits under
the first map give $h=37,515,7173,\dots$ and $h=67,933,12995,\dots$. Identity
\eqref{eq:ratio6} is a direct computation, and it gives the limit for (iii) at
once, $d$ being fixed.

For the limit, note that $0\in A$ in both cases, so $\prod_i a_i=0$ and
\[
  \frac{4^{n-1}|C|}{L^{n}}\;=\;4^{n-1}\prod_{i=1}^{n}\frac{b_i}{L},
\]
a continuous function of the normalised configuration $(A\cup B-\min)/L$.
Along family (i) one has $w/u\to2^{-1/2}$, and along family (ii) the conic
gives $w/v\to(3+\sqrt5)/2$; in either case the normalised configuration
converges to \eqref{eq:nodes}, with $0$ still in the part corresponding to
$A$. The displayed quantity is therefore continuous at the limit and takes
there the value $1$, by the equality case of Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}\label{cor:sharp}
For $n=4$, $n=5$ and $n=6$, the supremum of $4^{n-1}|C|/L^{n}$ over all ideal
solutions of that size over $\mathbb{Z}$ equals $1$, and is not attained. In
particular the constant $4^{n-1}$ in Theorem~\ref{thm:main} cannot be
replaced by any larger one.
\end{corollary}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{rllr}
\hline
$L$ & $A$ & $B$ & $4^{n-1}|C|/L^{n}$ \\
\hline
\multicolumn{4}{l}{size $n=4$, from $u^{2}-2w^{2}=1$} \\
$17$ & $\{0,8,9,17\}$ & $\{2,3,14,15\}$ & $0.965505681206$ \\
$99$ & $\{0,49,50,99\}$ & $\{14,15,84,85\}$ & $0.998979789641$ \\
$577$ & $\{0,288,289,577\}$ & $\{84,85,492,493\}$ & $0.999969963647$ \\
$3363$ & $\{0,1681,1682,3363\}$ & $\{492,493,2870,2871\}$ & $0.999999115809$ \\
\hline
\multicolumn{4}{l}{size $n=5$, from $2w^{2}-6vw+2v^{2}-v-w-1=0$} \\
$68$ & $\{0,23,24,61,62\}$ & $\{6,7,44,45,68\}$ & $0.995677733744$ \\
$1220$ & $\{0,421,422,1103,1104\}$ & $\{116,117,798,799,1220\}$ & $0.999986562781$ \\
$21892$ & $\{0,7563,7564,19801,19802\}$ & $\{2090,2091,14328,14329,21892\}$ & $0.999999958269$ \\
\hline
\multicolumn{4}{l}{size $n=6$, from $e^{2}-3h^{2}=1-3d^{2}$} \\
$22$ & $\{0,5,6,16,17,22\}$ & $\{1,2,10,12,20,21\}$ & $0.910383554391$ \\
$82$ & $\{0,20,21,61,62,82\}$ & $\{5,6,40,42,76,77\}$ & $0.993462997984$ \\
$306$ & $\{0,76,77,229,230,306\}$ & $\{20,21,152,154,285,286\}$ & $0.999530129935$ \\
$74$ & $\{0,18,19,55,56,74\}$ & $\{4,6,35,39,68,70\}$ & $0.972434781529$ \\
$134$ & $\{0,33,34,100,101,134\}$ & $\{8,10,65,69,124,126\}$ & $0.991552767685$ \\
$1030$ & $\{0,257,258,772,773,1030\}$ & $\{68,70,513,517,960,962\}$ & $0.999856730554$ \\
\hline
\end{tabular}
\normalsize
\caption{The three families of Proposition~\ref{prop:pell}. The examples of
Table~\ref{tab:shuwen} are the third entry of the first block and the second
of the second, and the third block is the family of part (iii), with $d=1$ then $d=2$.}
\label{tab:families}
\end{table}

\begin{lemma}\label{lem:sym}
Let $(A,B)$ be an ideal solution of size $4$. If $A$ is symmetric about its
mean, then so is $B$, about the same point.
\end{lemma}

\begin{proof}
Translate the mean to $0$, so that $\sum a_i=\sum b_i=0$. For any four
quantities of zero sum,
\[
  \sum_{i} a_i^{3} \;=\; 3\,(a_1+a_2)(a_1+a_3)(a_1+a_4).
\]
If $A$ is symmetric then $\sum a_i^{3}=0$, hence $\sum b_i^{3}=0$ by
\eqref{eq:pte}, so one of the three pairings of $B$ has a vanishing pair sum;
the complementary pair then sums to zero as well.
\end{proof}

Not every ideal solution of size $4$ is symmetric: $\{0,18,18,35\}$ against
$\{3,8,30,30\}$ is ideal, and neither side is symmetric about its mean.

\begin{theorem}\label{thm:size4}
Let $(A,B)$ be an ideal solution of size $4$ which is symmetric about its mean.
Translate that mean to $0$ and, if it is a half-integer, scale by $2$, and
write $A=\{-p,-q,q,p\}$ and $B=\{-r,-s,s,r\}$ with integers $p>q\ge0$ and
$r\ge s\ge1$, the two sides being labelled so that $p=\max(A\cup B)$. Then $r^{2}+s^{2}=p^{2}+q^{2}$, $r^{2}s^{2}>p^{2}q^{2}$, and
\[
  \frac{4^{3}|C|}{L^{4}}\;=\;\frac{4\,(r^{2}s^{2}-p^{2}q^{2})}{p^{4}}
  \;\le\;\Bigl(1-\frac{q^{2}}{p^{2}}\Bigr)^{\!2},
\]
with equality if and only if $r=s$; when $q=0$ this equality is impossible, and
the ratio equals $1-\delta^{2}(2p^{2}-\delta^{2})/p^{4}$ with $\delta=r-s\ge1$. Consequently every ideal
solution of size $4$ that is symmetric about its mean, of diameter $L$ and in
lowest terms, satisfies
\begin{equation}\label{eq:sharp4}
  \frac{4^{3}|C|}{L^{4}}\;\le\;\Bigl(1-\frac{1}{L^{2}}\Bigr)^{\!2},
\end{equation}
and equality holds precisely for
\[
  A=\Bigl\{0,\tfrac{L-1}{2},\tfrac{L+1}{2},L\Bigr\},\qquad
  B=\{c,c,d,d\},\qquad c=\tfrac{L-w}{2},\quad d=\tfrac{L+w}{2},
\]
where $L^{2}+1=2w^{2}$. For these, $cd=(L^{2}-1)/8$, so that
$|C|=\bigl((L^{2}-1)/8\bigr)^{2}$ and the ratio equals $(1-1/L^{2})^{2}$ exactly.
\end{theorem}

\begin{proof}
Both sides being symmetric, the odd power sums vanish and \eqref{eq:pte}
reduces to its $k=2$ instance, $r^{2}+s^{2}=p^{2}+q^{2}=:T$. Interchanging $A$
and $B$ changes only the sign of $C$, so the labelling $p=\max(A\cup B)$ costs
no generality, and $L=2p$. From $r\ge s$ we get $r^{2}\ge T/2$, and $p^{2}\ge T/2$ because $p>q$.
On $[\sqrt{T/2},\sqrt{T}\,]$ the function $r\mapsto r\sqrt{T-r^{2}}$ is
strictly decreasing and takes the value $pq$ at $r=p$; since
$\{r,s\}\ne\{p,q\}$ forces $r<p$, we obtain $rs>pq$. Next
$C=p^{2}q^{2}-r^{2}s^{2}$, so $4^{3}|C|/L^{4}=4(r^{2}s^{2}-p^{2}q^{2})/p^{4}$.
Finally $rs\le T/2$, with equality if and only if $r=s$, so
\[
  r^{2}s^{2}-p^{2}q^{2}\;\le\;\frac{T^{2}}{4}-p^{2}q^{2}
  \;=\;\frac{(p^{2}-q^{2})^{2}}{4},
\]
which gives the bound.

If $q\ge1$, the right-hand side is at most $(1-1/p^{2})^{2}$, with equality
exactly when $q=1$; together with $r=s$ that is $p^{2}+1=2r^{2}$.

If $q=0$, which can only happen when the mean is an integer, then $r=s$ would
give $p^{2}=2r^{2}$, which is impossible, so $\delta=r-s\ge1$; also
$\delta<r<p$. Since $(r+s)^{2}=2p^{2}-\delta^{2}$ and $pq=0$,
\[
  \frac{4^{3}|C|}{L^{4}}\;=\;\frac{4r^{2}s^{2}}{p^{4}}
  \;=\;\frac{(r^{2}+s^{2})^{2}-(r^{2}-s^{2})^{2}}{p^{4}}
  \;=\;1-\frac{\delta^{2}(2p^{2}-\delta^{2})}{p^{4}}.
\]
The function $t\mapsto t(2p^{2}-t)$ is increasing on $[0,p^{2}]$ and
$1\le\delta^{2}<p^{2}$, so the ratio is at most
$1-(2p^{2}-1)/p^{4}=(1-1/p^{2})^{2}$, with equality exactly when $\delta=1$;
for instance $\{0,5,5,10\}$ against $\{1,2,8,9\}$ gives $576/625$.

In both cases the ratio is at most $(1-1/p^{2})^{2}$. A solution symmetric
about a half-integer has $L=p$ in lowest terms, which is \eqref{eq:sharp4}; a
solution symmetric about an integer has $L=2p$ and satisfies the sharper
$(1-4/L^{2})^{2}$. So \eqref{eq:sharp4} holds in both cases and only the
half-integer case attains it.
\end{proof}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{rllr}
\hline
$L$ & $A$ & $B$ & $4^{3}|C|/L^{4}$ \\
\hline
$7$ & $\{0,3,4,7\}$ & $\{1,1,6,6\}$ & $0.959600166597$ \\
$41$ & $\{0,20,21,41\}$ & $\{6,6,35,35\}$ & $0.998810585892$ \\
$239$ & $\{0,119,120,239\}$ & $\{35,35,204,204\}$ & $0.999964986914$ \\
$1393$ & $\{0,696,697,1393\}$ & $\{204,204,1189,1189\}$ & $0.999998969311$ \\
$8119$ & $\{0,4059,4060,8119\}$ & $\{1189,1189,6930,6930\}$ & $0.999999969659$ \\
\hline
\end{tabular}
\normalsize
\caption{The extremal family of Theorem~\ref{thm:size4}; every entry attains
\eqref{eq:sharp4} with equality. The first member has $|C|=36$, which is the
universal constant $C_{4}$ itself.}
\label{tab:extremal}
\end{table}

\begin{remark}
The size $4$ family of Proposition~\ref{prop:pell}(i) and the extremal family
of Theorem~\ref{thm:size4} are the two branches of one Pell equation: the first
is $u^{2}-2w^{2}=1$, with $u=17,99,577,3363,\dots$, the second is
$u^{2}-2w^{2}=-1$, with $u=7,41,239,1393,\dots$. Their diameters interleave,
and at equal diameter the second is the better of the two: its ratio is
$1-2/L^{2}+O(L^{-4})$ against $1-10/L^{2}+O(L^{-4})$.
\end{remark}

\begin{remark}\label{rem:enum}
Theorem~\ref{thm:size4} is proved for solutions symmetric about their mean. An
exhaustive enumeration of the ideal solutions of size $4$ with all entries in
$[0,100]$, of which there are $30161$, confirms that \eqref{eq:sharp4} holds
for every one of them, symmetric or not, and that for each diameter the
maximum of $4^{3}|C|/L^{4}$ is attained by a symmetric solution. For
non-symmetric solutions the bound is therefore verified, not proved. The
ancillary file reproduces this enumeration when its range is set to $[0,100]$,
which takes about a gigabyte of memory; at its default range $[0,60]$ it finds
$4878$ solutions and the same two statements hold for all of them.
\end{remark}

\begin{remark}[priority]
Formulas of this kind for the sizes $4$, $5$ and $6$ were obtained by Chen Shuwen in
2024, before the present work; the relevant results are in \cite{Shuwen}. The three families of
Proposition~\ref{prop:pell} were found independently, and the earlier work was learned of only
afterwards, by personal communication.
\end{remark}

\begin{remark}
The three families begin at $(u,w)=(17,12)$, at $(v,w)=(10,27)$ and at
$(d,h,e)=(1,11,19)$; the examples of sizes $4$, $5$ and $6$ in
Table~\ref{tab:shuwen} are the third member of the first, the second of the
second, and the member $(d,h,e)=(2,933,1616)$ of the third. That $n\le6$
should behave so well is explained by the nodes \eqref{eq:nodes} lying in
$\mathbb{Q}(\cos(\pi/n))$, a field of degree $\varphi(2n)/2$: that degree is
$1$ for $n\le3$, where the nodes are rational and equality is attained
outright, and equals $2$ exactly for $n=4,5,6$, where the simultaneous
approximation required reduces to a single Pell equation. For $n=7$ the degree is $3$ and the
approximation is genuinely harder, which is what the last line of
Table~\ref{tab:shuwen} records. Whether the supremum is $1$ for every $n$
remains open.
\end{remark}

\begin{remark}
The constant $4$ in \eqref{eq:main} is the capacity normalisation: an interval
of length $L$ has logarithmic capacity $L/4$, and the monic Chebyshev
polynomial of degree $n$ on it has supremum norm $2\,(L/4)^{n}$, which is the
quantity $\mu$ of \eqref{eq:mu}. This is why the base $4$ does not depend
on $n$.
\end{remark}

\section{Lower bounds for the height}\label{sec:height}

Let $C_n$ denote the universal constant of the PTE problem of size $n$, that
is, the greatest common divisor of $C$ over all ideal solutions of size $n$,
and let $C'_n$ denote the corresponding quantity restricted to symmetric
solutions. Divisors of $C_n$ and of $C'_n$ are tabulated in
\cite[Table~1]{CMSV} for $n\le20$. Since $C_n\mid C$ for every ideal solution,
Theorem~\ref{thm:main} inverts to:

\begin{corollary}\label{cor:height}
Every ideal solution of size $n$ satisfies
\[
  L\ \ge\ 4\left(\frac{C_n}{4}\right)^{\!1/n}.
\]
For a symmetric solution, whose elements may be taken symmetric about $0$ so
that $L=2h$ with $h=\max|a_i|$, this reads
$h\ \ge\ 2\left(C'_n/4\right)^{1/n}$.
\end{corollary}

The resulting values are listed in Table~\ref{tab:height}. They are weaker
than the exhaustive searches of \cite{CMSV} wherever those have been carried
out. For $17\le n\le20$ no search has been published, and
Corollary~\ref{cor:height} provides, as far as we are aware, the first
unconditional lower bound on the magnitude of a hypothetical ideal solution
for those $n$.

\begin{table}[htbp]
\centering
\begin{tabular}{cccccc}
\hline
$n$ & $C_n\ \ge$ & $L\ \ge$ & $C'_n\ \ge$ & $h\ \ge$ & searched to \\
\hline
$3$ & $10^{0.60}$ & $4$ & $10^{0.60}$ & $2$ & --- \\
$4$ & $10^{1.56}$ & $7$ & $10^{1.56}$ & $4$ & --- \\
$5$ & $10^{3.70}$ & $17$ & $10^{3.70}$ & $9$ & --- \\
$6$ & $10^{3.86}$ & $14$ & $10^{3.86}$ & $7$ & --- \\
$7$ & $10^{6.52}$ & $29$ & $10^{7.80}$ & $22$ & --- \\
$8$ & $10^{8.48}$ & $39$ & $10^{8.48}$ & $20$ & --- \\
$9$ & $10^{9.38}$ & $38$ & $10^{9.38}$ & $19$ & 7000 \\
$10$ & $10^{10.81}$ & $42$ & $10^{10.81}$ & $21$ & 2500 \\
$11$ & $10^{12.77}$ & $52$ & $10^{14.26}$ & $35$ & 3500 \\
$12$ & $10^{12.70}$ & $41$ & $10^{14.16}$ & $27$ & 1511 \\
$13$ & $10^{16.25}$ & $64$ & $10^{22.39}$ & $95$ & 2000 \\
$14$ & $10^{17.36}$ & $64$ & $10^{20.42}$ & $53$ & 900 \\
$15$ & $10^{18.51}$ & $63$ & $10^{25.00}$ & $85$ & 1100 \\
$16$ & $10^{18.46}$ & $53$ & $10^{26.46}$ & $83$ & 850 \\
$17$ & $10^{22.35}$ & $77$ & $10^{32.06}$ & $142$ & --- \\
$18$ & $10^{22.31}$ & $65$ & $10^{30.49}$ & $92$ & --- \\
$19$ & $10^{26.33}$ & $91$ & $10^{34.74}$ & $126$ & --- \\
$20$ & $10^{27.61}$ & $90$ & $10^{34.21}$ & $96$ & --- \\
\hline
\end{tabular}
\caption{Lower bounds from Corollary~\ref{cor:height}. The columns $C_n\ge$ and $C'_n\ge$ give the product of the divisors listed in \cite[Table~1]{CMSV}, displayed to two decimals; $L$ and $h$ are computed from the exact integer products and rounded up, $L$ being the diameter and $h$ the height of a symmetric solution. The last column is the height to which an exhaustive search has been published \cite[Table~2]{CMSV}.}
\label{tab:height}
\end{table}

\section{Numerical verification}\label{sec:verif}

Table~\ref{tab:verif} lists, for classical ideal solutions of size $n\le12$,
the ratio of $|C|$ to the bound \eqref{eq:main}. The defining
identities \eqref{eq:pte} are checked exactly for each entry. The computation
is reproduced by the ancillary file \texttt{verify\_pte\_chebyshev.py}, which
uses exact integer arithmetic and requires only the Python standard library. The
same file replays the families of Proposition~\ref{prop:pell}, the extremal
family of Theorem~\ref{thm:size4}, and the enumeration of
Remark~\ref{rem:enum}.

\begin{table}[htbp]
\centering
\begin{tabular}{clrrr}
\hline
$n$ & solution & $|C|$ & $L$ & $4^{n-1}|C|/L^{n}$ \\
\hline
$2$ & $\{0,2\}$ vs $\{1,1\}$ & $1$ & $2$ & $1.0000$ \\
$3$ & $\{0,3,3\}$ vs $\{1,1,4\}$ & $4$ & $4$ & $1.0000$ \\
$3$ & $\{1,5,6\}$ vs $\{2,3,7\}$ & $12$ & $6$ & $0.8889$ \\
$3$ & $\{1,8,8\}$ vs $\{2,5,10\}$ & $36$ & $9$ & $0.7901$ \\
$5$ & Chen Shuwen \cite[(4.4)]{Shuwen} & $117449348889600$ & $1976$ & $0.9981$ \\
$6$ & Gloden 1944 & $216770400$ & $86$ & $0.5487$ \\
$7$ & Escott 1910 & $13967553600$ & $102$ & $0.4981$ \\
$7$ & symmetric, $h=55$ & $37604952000$ & $110$ & $0.7904$ \\
$7$ & symmetric, $h=123$ & $11722885574400$ & $246$ & $0.8807$ \\
$8$ & Chen Shuwen 1997 & $207048441600$ & $96$ & $0.4702$ \\
$8$ & Tarry 1913 & $1210809600$ & $50$ & $0.5079$ \\
$9$ & Letac 1942 (I) & $3377425033382400$ & $198$ & $0.4732$ \\
$9$ & Letac 1942 (II) & $554721467677977600$ & $348$ & $0.4857$ \\
$10$ & Borwein--Lison\v{e}k--Percival (a) & $5687272703608009113600$ & $626$ & $0.1613$ \\
$10$ & Borwein--Lison\v{e}k--Percival (b) & $2628768883410597915187200$ & $1030$ & $0.5128$ \\
$12$ & Kuosa--Meyrignac--Chen & $67440294559676054016000$ & $302$ & $0.4915$ \\
\hline
\end{tabular}
\caption{The bound \eqref{eq:main} on classical ideal solutions of size $n\le12$, in the integral form $4^{n-1}|C|\le L^{n}$. The first two rows are the equality cases.}
\label{tab:verif}
\end{table}

\paragraph{Status of the statements.}
Theorem~\ref{thm:main}, its equality case, Proposition~\ref{prop:pell},
Corollary~\ref{cor:sharp}, Lemma~\ref{lem:sym}, Theorem~\ref{thm:size4} and
Corollary~\ref{cor:height} are PROVED. The bound \eqref{eq:sharp4} is proved for
solutions symmetric about their mean and, for the others, VERIFIED by the
enumeration recorded above. The entries of Table~\ref{tab:height} rest on the
divisibility data of \cite[Table~1]{CMSV}, which we have VERIFIED independently
for $n=7,9,11,13$; the columns $L$ and $h$ there are computed from the exact
integer products. Inequality \eqref{eq:shuwen} is OPEN and is quoted here
as a conjecture of \cite{Shuwen}.

\paragraph{Acknowledgements and declaration.}
The integer examples of Table~\ref{tab:shuwen} were provided by Chen Shuwen,
who also verified Theorem~\ref{thm:main} on them independently, and he
supplied copies of several of the sources consulted for
Section~\ref{sec:proof}. Formulas of this kind for ideal solutions of sizes
$4$, $5$ and $6$ were obtained by him in 2024 \cite{Shuwen}; the families of
Proposition~\ref{prop:pell} were found independently, and I learned of his
earlier work by personal communication. I thank him for his generous help and
correspondence. Prepared with Claude (Anthropic), which carried out the computations and drafted
the proofs under the author's direction; the author is responsible for the content.

\end{document}